\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{linkblue}{HTML}{1B5078}
\usepackage[colorlinks=true,allcolors=linkblue,pdfusetitle]{hyperref}

\newtheorem*{theorem}{Theorem}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\title{When a constant rule beats the nearest-mean classifier}
\author{Jesse Silver}

\begin{document}
\begin{abstract}
Consider three equally likely planar Gaussians with identity covariance and
means forming an equilateral triangle on the unit circle. From any $x$
with $\norm{x}<4$, a Euclidean perturbation of length at most $5$ can
reach any vertex. Markov's inequality gives the nearest-mean rule an
adversarial risk of at least $13/16$, compared with $2/3$ for constant prediction.
\end{abstract}
\maketitle

Fix $p\ge2$ and $\mu>0$. In each of the equally likely classes $k\in K=\{0,1,2\}$ we observe
\[
  X\sim\mathbb P_k=\mathcal N(m_k,I_p),\qquad
  m_k=\mu\bigl(\cos(2\pi k/3),\sin(2\pi k/3),0,\ldots,0\bigr)\in\mathbb R^p.
\]
Using outer probability $\mathbb P_k^*$, define the risk of a Borel rule
$f\colon\mathbb R^p\to K$ at Euclidean budget $\varepsilon\ge0$ by
\[
  R_\varepsilon(f)=\frac13\sum_{k\in K}
  \mathbb P_k^*\bigl\{x:\exists\,\delta\in\mathbb R^p,\,
  \norm{\delta}\le\varepsilon,\ f(x+\delta)\ne k\bigr\}.
\]

Let $g(x)$ be the least label minimizing $\norm{x-m_k}$. This rule is
Borel by continuity of the distances and is a Bayes rule since the
class densities are proportional to $\exp(-\norm{x-m_k}^2/2)$.

Dobriban, Hassani, Hong and Robey~\cite[Conjecture~D.1]{DHHR} propose that
$R_\varepsilon(g)\le R_\varepsilon(f)$ for all $p\ge2$, $\mu,\varepsilon>0$
and all such $f$. In their distance formula we read $\arg\min$ for $\arg\max$, as in their diagram.

\begin{theorem}
For $p=2$, $\mu=1$ and $\varepsilon=5$, the constant rule $c(x)=0$ satisfies
\[
  R_5(c)=\frac23,\qquad R_5(g)\ge\frac{13}{16}=R_5(c)+\frac7{48}.
\]
\end{theorem}

\begin{proof}
The safe region $S_k$ in Figure~\ref{fig:fig1} consists of the centers
of closed disks of radius $5$ contained in the Voronoi cell
$V_k=\{z:g(z)=k\}$. The open red disk misses all three safe regions
because every point in it can reach every vertex.

Indeed, for true label $k$, choose $y=m_1$ if $k=0$ and $y=m_0$ otherwise.
Each vertex is its own unique nearest mean, so $g(y)\ne k$.
For $\norm{x}<4$ the perturbation $\delta=y-x$ forces an error since
\[
  \norm{\delta}\le\norm{y}+\norm{x}<1+4=5,\qquad
  g(x+\delta)=g(y)\ne k.
\]
Figure~\ref{fig:fig2} shows the choice $y=m_0$ for class $1$.

Under $\mathbb P_k$ each coordinate has variance one, so the sum of
the two second moments is
\[
  \mathbb E_k\norm{X}^2
    =\sum_{i=1}^2\bigl(1+(m_k)_i^2\bigr)=2+\norm{m_k}^2=3.
\]
By Markov's inequality the error probability in each class is at least
\[
  \mathbb P_k(\norm{X}<4)
  =1-\mathbb P_k(\norm{X}^2\ge16)
  \ge 1-\frac3{16}=\frac{13}{16}.
\]
Averaging gives $R_5(g)\ge13/16$.

For any means and any $\varepsilon\ge0$, the Borel rule $c$ never errs
on class $0$. On classes $1$ and $2$ it errs even for $\delta=0$.
Thus $R_\varepsilon(c)=2/3$ and $R_5(g)-R_5(c)\ge13/16-2/3=7/48>0$,
disproving the conjecture.
\end{proof}

\begin{figure}[!t]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/fig1.pdf}
  \caption{The circles about the unit means are Gaussian density contours
  of radii $1/2$ and $1$. Eroding each $120^\circ$ Voronoi cell $V_k$ by a
  closed disk of radius $5$ moves both sides inward by $5$. Facing edges
  are then $10$ apart, and the apex of $\overline{S_k}$ lies at radius
  $5/\sin 60^\circ=10/\sqrt3$.}
  \label{fig:fig1}
\end{figure}

\begin{figure}[!t]
  \centering
  \includegraphics[width=0.92\linewidth]{figures/fig2.pdf}
  \caption{For class $1$, the closed disk of radius $5$ about the wrong
  vertex $m_0$ contains every $x$ with $\norm{x}<4$. Applying the same
  argument to each class and using Markov's inequality gives the lower
  bound $13/16$ for the nearest-mean rule, exactly $7/48$ above the constant
  rule's risk of $2/3$.}
  \label{fig:fig2}
\end{figure}

Dai et al.~\cite[Appendix~E.1]{Dai} compared the two rules on finite
samples from three planar Gaussians. The counterexample above has been
verified in Lean~4.

\end{document}